\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[letterpaper,top=1.04in,bottom=1.02in,left=1.03in,right=1.03in,headheight=14pt]{geometry}
\usepackage{xcolor,tikz,fancyhdr}
\usetikzlibrary{arrows.meta,decorations.markings,calc}
\definecolor{sea}{HTML}{00665C}
\definecolor{ink}{HTML}{18354B}
\definecolor{hot}{HTML}{A83D17}
\definecolor{axis}{HTML}{829CA9}
\definecolor{soft}{HTML}{E3F3EF}
\usepackage[font=small,labelfont=bf,margin=6pt]{caption}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={Adam Guetz}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\DeclareMathOperator{\Gr}{Gr}

\DeclareMathOperator{\row}{row}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Sym}{Sym}
\newcommand{\C}{\mathbb C}

\newcommand{\ii}{\mathrm i}
\newcommand{\T}{\mathbb C^{*}}
\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks[1]
\newcommand{\runningtitle}{Fibers and branches of critical measurement maps}
\newcommand{\tr}{^{\mathsf T}}

\newcommand{\level}{Q_\beta}
\newcommand{\Int}{\operatorname{Int}}
\newcommand{\E}{\mathcal E}
\newcommand{\mc}{\mathcal M}
\hypersetup{pdftitle={Fibers and branches of critical measurement maps}}
\title{Fibers and branches of\\critical measurement maps}
\author{Adam Guetz\thanks{Learned Response Labs. ORCID
\href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}.
\texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}.
See “A note on process” for authorship and review status.}}
\date{December 23, 2026}

\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{slashbig}{002F}
\pdfglyphtounicode{slashBig}{002F}
\pdfglyphtounicode{slashbigg}{002F}
\pdfglyphtounicode{slashBigg}{002F}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{tildewide}{0303}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{intersectiondisplay}{22C2}

\begin{document}
\maketitle
\begin{abstract}
Can the dimension of a fiber detect a failure of openness?
For the critical measurement map in $\Gr(3,8)$ a projective line
in the positive Zariski closure meets the admissible image at a
single point with the usual four lifts. In $\Gr(3,7)$ the two
ordinary lifts at an exceptional value cover the same analytic
branch. An omitted arc lies on the other branch.
We give an inverse from consecutive products of binary linear forms
and a test for relative interior on every collision pattern in these
two cases and in $\Gr(k,2k)$ for all $k\ge3$. In the balanced case
positive-dimensional fibers occur exactly on the diagonal, whereas
finite fibers can also occur outside the interior from rank four on.
These results are proof candidates pending external review.
\end{abstract}

\section{The question and the examples}\label{sec:intro}
For the shift $f_{k,n}(i)=i+k$ let $Y=Y_{k,n}$ be the Zariski
closure of the positive critical cell in the complex Grassmannian
$\Gr(k,n)$. Write $I=I_{k,n}$ for the image of the regular measurement
map on admissible complex parameters and put
\[
 \E=I\setminus\Int_Y I=I\cap\overline{Y\setminus I}^{\,Y}.
\]
Thus $\E$ records precisely the included points that prevent $I$
from being relatively open, the question in
\cite[Problem~5.2(2)]{Gal}. In rank two the four-point example
of \cite{allparts} belongs to a classification in which $\E$ is
also the locus of positive-dimensional gauge-fixed fibers \cite{ranktwo}.
The present arguments start directly from the measurement formula.

\begin{theorem}[A line with one included point]\label{thm:line}
In $\Gr(3,8)$ set $F=(-1,1,-1)\tr$ and
\begin{equation}\label{eq:line}
 M(z)=[I_3\mid F,\ e_1,\ e_2,\ z e_2+(1-z)e_3,\ z e_1-(1-z)F].
\end{equation}
The projective closure $\Lambda$ of $\row M(z)$ in Pl\"ucker
coordinates is a line in $Y_{3,8}$, and
\[
 \Lambda\cap I_{3,8}=\{\row M(0)\}.
\]
The gauge-fixed fiber there has four points, the generic cardinality.
\end{theorem}

Section~\ref{sec:line} derives this line from products of two linear
forms. The essential step is to change row basis \emph{before} taking a limit. The first product basis becomes singular at the limit.
The resulting plane can retain a second factorization with different
signs. That factorization can cease to exist immediately along the line.

\begin{theorem}[Balanced cells]\label{thm:balanced}
For $n=2k$, $k\ge3$, an included plane has zero, one or $k$ proportional
pairs of opposite columns. With no such pair it is interior and has
$2\gcd(2k,k-1)$ lifts. With $k$ such pairs it is diagonal in the
first basis chart. The included diagonal points are all in $\E$,
with fibers of dimension $k-1$. With exactly one pair the fiber is
finite. These points are interior for $k=3$. For $k\ge4$ the additional
points of $\E$ are exactly the one-pair values with zero mixed conic
coefficient and a repeated squared slope, in the coordinates of
Theorem~\ref{thm:one}.
\end{theorem}

\begin{theorem}[Rank three on seven and eight labels]\label{thm:unbalanced}
For $n=7$, $\E$ consists of $112$ disjoint curves, each an open conic.
Every point on them has two lifts covering the same smooth branch.
Each such point has two preimages in the normalization. On the other
branch a divisor outside the common surface is omitted.
For $n=8$, $\E$ can occur only for the repeated direction word
$ABCDABCD$. On this word membership in the interior is equivalent
to regularity of both repetition signs in Theorem~\ref{thm:repeated}.
\end{theorem}

The counts here are for labeled columns. The topology for the
interior is always the Zariski topology in the \emph{whole} $Y$.
When discussing local branches and neighborhoods of individual
lifts we explicitly use complex analytic germs.

\section{Consecutive products and the projective line}\label{sec:line}
\subsection{Deriving the extended map}

Suppose $k\ge3$ and $n\ge2k$, and put $d=k-1$.
In \cite[Def.~1.5]{Gal} the arrow to $j^-$ starts at $(j-k)^+$.
The intervening clockwise arc contains the two marked points of each
label $j-k+1,\ldots,j-1$. Since $n\ge2k$, a second arrow has exactly
one endpoint there precisely for cyclic distance $1,\ldots,d$ of
its terminal label from $j$. The crossing graph is connected.
Use the shifted variables
\[
 s=(t_2,\ldots,t_n,-t_1),\qquad s_{i+n}=-s_i,\qquad s_k=1.
\]
The gauge-fixed domain $P$ consists of nonzero entries with
$s_i^2\ne s_j^2$ at those distances \cite[Def.~1.12, eqs.~(5.1)--(5.2)]{Gal}.
We count all lifts in this gauge. Set
\[
 V_i=v(s_i)=s_i^{-1}X_0+s_i Z_0,\qquad
 T_i=V_i V_{i+1}\cdots V_{i+d-1}\in\Sym^d\C^2.
\]
Products are read in the monomial basis $X_0^{d-h}Z_0^h$, $0\le h\le d$.
They satisfy $T_{i+n}=(-1)^d T_i$.

\begin{proposition}\label{prop:product}
The regular measurement $\mc$ on $P$ has columns $T_i$, up to an
invertible row change. Every cyclic block of $k$ columns is independent.
One has $I=\mc(P)$ and $\overline I=Y$.
\end{proposition}

\begin{proof}
For the shift the affine necklace at cut $i$ is
$\{i,\ldots,i+d\}$, leaving $\{i+1,\ldots,i+d\}$ after deleting $i$.
The affine sign convention of \cite[eqs.~(2.3), (6.1)--(6.2)]{Gal}
gives, up to a common constant,
\[
 \prod_{j=i}^{i+d-1}(z/s_j-s_j/z)
     =\sum_{h=0}^d(-1)^h(T_i)_h z^{d-2h}.
\]
On the dense open set of distinct squares the curve theorem
\cite[Thm.~6.2]{Gal} identifies the measurement with the span of
these coefficient rows, since the modes are independent.

For a relation on $T_i,\ldots,T_{i+d}$ evaluate at $(-s_j^2,1)$
for $j=i+d-1,\ldots,i$ in descending order. The columns from $T_i$
through $T_j$ vanish and $T_{j+1}$ does not. Each step eliminates
the last remaining coefficient until only the nonzero $T_i$ remains.
This gives full rank on all of $P$. Thus the product formula defines
a regular map there. It agrees everywhere with the extension of
\cite[Prop.~5.1]{Gal} by density and separatedness, including where a
graph's entire vector of raw matching sums is zero.

Positive measurements agree with the phase measurements by
\cite[\S4.3, Lem.~5.13]{Gal}, using a contracted graph. Common scaling
of the parameters is a row change, so the gauge is harmless. Increasing
angles of width less than $\pi$, with $\theta_{k+1}=0$, contain a product
of arcs in the free phases. Laurent interpolation in one variable at
a time gives Zariski density. This proves the closure assertion and
also irreducibility of $Y$.
\end{proof}

A signed cyclic shift followed by regauging preserves the problem.
Negating factors independently also acts on planes. For periodic
signs $e_i$ multiply column $j$ by $\prod_{i=j}^{j+d-1}e_i$.
The operations are invertible on the gauge slice after common
rescaling. They preserve $I,Y,\E$ and the sizes of fibers.

\subsection{Two ways to read a factor}
Let $C$ be any matrix representing a measured plane, usually normalized
by its first $k$ columns. The projective covector $D_j$ annihilating
$C_{j-d+1},\ldots,C_j$ is well defined by Proposition~\ref{prop:product}.
In the product coordinates it is evaluation at the root of $V_j$,
since those $d$ independent columns contain the factor. Thus
\begin{equation}\label{eq:dual}
 D_i\parallel D_j\quad\Longleftrightarrow\quad V_i\parallel V_j .
\end{equation}
Every lift has exactly the same pattern of equal directions.

For any two independent factors $X,Z$, the product of the original
two coefficients of $xX+yZ$ becomes
\[
 \level(x,y)=x^2+\beta xy+y^2,\qquad \beta^2\ne4.
\]
Each factor has level one. Conversely, if $Z$ has the gauge value,
take $Z=v(1)$ and $X=v(\lambda)$ with
$\lambda+\lambda^{-1}=\beta$. Then $s_i=\lambda x_i+y_i$ because
$(\lambda x_i+y_i)(\lambda^{-1}x_i+y_i)=1$.
Interchange the roles for $X$ gauged. An ordered list of level-one
forms with distinct directions at the required distances therefore
gives admissible lifts. In particular two proportional unit forms
are equal up to sign.

\subsection{An explicit degeneration in rank three}
\begin{proof}[Proof of Theorem~\ref{thm:line}, apart from generic cardinality]
Use $\beta=0$, $Z=v(1)$, $X=v(\ii)$ and, with square roots positive
at zero, set
\[
 A_t=\sqrt{1+(t-1)^2},\quad D(t)=\frac{X+(t-1)Z}{A_t},
 \quad B=D(0),\quad v=(1-z)t .
\]
For fixed $z$ near zero and small nonzero $t$ take the list
\[
 (X,B,Z,D(t),-X,-B,-Z,-D(v)).
\]
Every form has level one. The slopes $t-1,v-1$ avoid the slope $-1$
of $B$ and neither is an axis. Equality at positions $4,8$ is allowed.
The first pivot determinant in the $X,Z$ basis is $t/(2A_t)$.
After normalizing this block, columns $4,5,6$ are respectively
\[
 F_t=(-\sqrt2/A_t,(1-t)\sqrt2/A_t,-1)\tr,\qquad e_1,\quad e_2 .
\]
Writing $D(v)=uB+wD(t)$ gives
$u=z\sqrt2/A_v$ and $w=(1-z)A_t/A_v$. The last two columns are
$u e_2+w e_3$ and $u e_1-w F_t$, using $V_9=-X$.
Letting $t\to0$ gives \eqref{eq:line}. Both moving columns in that
matrix have derivative $e_2-e_3$, so every Pl\"ucker minor is affine
in $z$. The first minor is one, and columns $1,7,3$ give $z$.
The algebraic closure of the arc is therefore a line contained in $Y$.
At infinity the first pivot vanishes, ruling out any lift.

For an arbitrary lift at finite $z$, call its first four factors
$X,B,Z,W$. The identities $V_5V_6=XB$ and $V_6V_7=BZ$ force
$V_5=rX,V_6=rB,V_7=rZ$ for some $r=\pm1$ by unique factorization
and the unit levels. Write $B=mX+\nu Z$, $W=pX+qZ$.
The identity $BW=pXB+qBZ=mXW+\nu ZW$ makes the fourth column
\[
 r(p/m,q/m,-\nu/m)\tr=(-1,1,-1)\tr.
\]
Column seven forces $V_8=r(zB+(1-z)W)$, so column eight must be
$-rz e_1-(1-z)F$. For $z\ne0$ equality forces $r=-1$ and then
$W=B$, forbidden at distance two. The same sign is impossible at zero.

At zero with $r=1$ we get $B=m(X+Z)$ and $W=m(-X+Z)$.
Their levels give $\beta=0$, $m^2=1/2$. The complete fiber in
shifted order is therefore
\begin{equation}\label{eq:linefiber}
 \left(\lambda,\frac{\sigma(\lambda+1)}{\sqrt2},1,
              \frac{\sigma(1-\lambda)}{\sqrt2}\right)
 \ \text{repeated twice},\qquad \lambda=\pm\ii,\quad\sigma=\pm1 .
\end{equation}
All four lists are admissible. Generic cardinality follows in
Theorem~\ref{thm:inverse}.
\end{proof}

\section{Recovering factors on an open set}\label{sec:inverse}

For the rest of the paper take $n=2k$ with $k\ge3$, or $(k,n)=(3,7)$
or $(3,8)$. Put $g=\gcd(n,d)$, which is one or two. A direction means
a projective class of a linear factor, equivalently the class of $D_j$.

\begin{theorem}[Recovery from a projective frame]\label{thm:inverse}
An included plane with at least $k+2$ distinct directions has a Zariski
open neighborhood in $Y$ contained in $I$. The directions and a
representative of the factors up to changes of binary basis and one
scale per cycle of addition by $d$ are rational functions on suitable
open patches. The gauge-fixed fiber has $2g$ points, related by inversion
and, for $g=2$, by negating the other parity class. These patches cover
exactly the included points with at least $k+2$ directions.
\end{theorem}

\begin{proof}
Work on the open set of nonzero cyclic $k$-minors, representing
the $D_j$ by signed maximal minors. In coordinates $V_j=x_j X+y_j Z$
the dual rows are projectively the evaluation rows
\[
 N_j=\big((-y_j)^{d-h}x_j^h\big)_{h=0}^d
\]
up to one common change of coordinates. A determinant of $k$ of
these rows is, up to sign, the product of the pairwise brackets
$x_i y_j-x_j y_i$ by the homogeneous Vandermonde identity.

\emph{Directions.}
Choose $k+2$ distinct directions, designating three of them $b,c,e$.
Send these to $0,1,\infty$ in the coordinate $x/y$. For any $j$ choose
an ordered list $L$ of $k-2$ indices from the other $k-1$ choices
avoiding the direction of $j$. Write $[L,i,h]$ for the determinant of
the $D$ rows in that order. The recovered direction is
\begin{equation}\label{eq:cross}
 [x_j:y_j]=
 \big[[L,j,b][L,c,e]:[L,j,e][L,c,b]\big].
\end{equation}
Indeed all row scalings and brackets involving $L$ cancel in the ratio,
leaving the cross ratio. The projective formula also works at zero and
infinity. Choose representatives $A_j=x_jX+y_jZ$ by setting a nonzero
coordinate to one and take $A_{j+n}=-A_j$.

\emph{One common row change.}
Take $k$ selected rows to form invertible matrices $D_0,N_0$.
For a further selected label $a$ put
\[
 u=D_aD_0^{-1},\qquad w=N_aN_0^{-1},\qquad
 T=N_0^{-1}\diag(u_i/w_i)D_0 .
\]
All frame entries in $u,w$ are nonzero. Right multiplication by $T$
takes the chosen $N$ rows projectively to the $D$ rows and takes
$N_a$ to $D_a$. The $k+1$ points form a projective frame. On genuine
inputs the change of binary basis induces just such a transformation
on evaluations, so it agrees with $T$ up to one scalar. Equivalently
$TC_i$ is proportional to the product of the recovered factors in
its window, since it is annihilated by its $d$ evaluation rows.

\emph{Relative scales.}
Read off nonzero $c_i$ from a nonzero product coefficient in
$TC_i=c_i A_i\cdots A_{i+d-1}$. Extend $c_{i+n}=c_i$. To replace
$A_i$ by $U_i=b_i A_i$ solve the cyclic equations
\begin{equation}\label{eq:scales}
 \frac{b_{i+d}}{b_i}=\frac{c_{i+1}}{c_i},\qquad b_{i+n}=b_i .
\end{equation}
Begin each of the $g$ cycles at one. For actual inputs each cycle
closes by division of consecutive window products. The products of
the $U_i$ then match $TC_i$ up to one common scalar. Two solutions
differ by one constant per cycle. Each window uses the same number
of indices of each cycle.

\emph{Levels and lifts.}
For $g=2$ some parity class has at least three distinct directions.
Indeed in balanced odd rank each parity consists of $k$ distinct
directions, and for eight labels at least five directions suffice
by counting. Rotate such a class to contain $k$ if necessary. When
$g=1$ use the single class. Use $X=U_k,Z=U_{k-g}$ as basis and
rewrite $U_i=x_iX+y_iZ$ in this basis. These anchors are independent
by their cyclic distance. A third direction in the same class fixes
\[
 \beta=\frac{1-x_j^2-y_j^2}{x_jy_j}.
\]
Transporting the original level form and compensating for the common
scale gives level one on that class and, when $g=2$, a common nonzero
level $\mu$ on the other class. Require $\beta^2\ne4$, $\mu\ne0$
when applicable and distinct directions at all crossing pairs. All
lifts are given by
\begin{equation}\label{eq:framefiber}
 \lambda+\lambda^{-1}=\beta,\qquad
 s_i=\begin{cases}
 x_i+\lambda y_i &i\equiv k\pmod g,\\
 \rho(x_i+\lambda y_i)&\text{otherwise},\quad\rho^2=\mu^{-1}.
 \end{cases}
\end{equation}
The two values of $s_{k-g}=\lambda$ are distinct, and the extra sign
when present is independent. Conversely the level equations supply
the reciprocals and \eqref{eq:scales} supplies the products, proving
the claimed fiber description. The unordered orbit is rationally
recovered even if a particular lift requires quadratic extensions.

\emph{Openness.}
Keep the chosen determinants, denominators and selected components
nonzero. Impose the open tests just stated. All other equations,
including the product proportionalities, cycle closures and equal
levels, are regular identities on this patch of $Y$. They hold on
its dense intersection with $I$, since their derivation used only the
nonvanishing just imposed, so hold throughout. Thus all points
of the patch lift, without requiring that any original direction
coincidences persist. A frame with the required $k+2$ distinct
directions exists exactly under the stated hypothesis.
\end{proof}

For instance $s=(2,3,5,1,2,3,11,13)$ at $(4,8)$ is exactly at the
six-direction threshold. Addition by three follows
$1,4,7,2,5,8,3,6,1$, leaving only simultaneous inversion.
Distinct directions occur on a nonempty open set in every case.
In particular the generic degree for $(3,8)$ is four, completing
Theorem~\ref{thm:line}. The same argument also gives $\dim Y=n-1$
in these cases by generic finiteness.

\begin{lemma}[Retaining all candidate roots]\label{lem:finite}
Let $U$ be open in $Y$. Adjoin roots of monic equations over $U$,
then impose closed identities, obtaining $p:Z\to U$. Suppose every
actual lift over $U$ supplies a point of $Z$. Suppose further that
outside a closed set $D\subset Z$ each candidate produces an actual
lift of its projection. If $y\in U$ and $p^{-1}(y)\cap D$ is empty,
then $y\in I$ and $y$ is interior.
\end{lemma}
\begin{proof}
The projection is finite and hence closed. Its image contains
$I\cap U$, dense in $U$, so equals $U$. Then $U\setminus p(D)$
is the required neighborhood.
\end{proof}

We also use the lemma to shrink an open set before a further adjunction.
For instance an expression nonzero on every remaining root over $y$
can be inverted after removing the closed image of its zero set.
The closed identities must retain their meaning even when a proposed
product basis loses rank.

\section{The diagonal in every balanced rank}\label{sec:diag}

Let $n=2k$. Only opposite factor directions may coincide.
Suppose $b$ of the $k$ opposite pairs of factors are proportional.
A pair of opposite columns is proportional exactly when all $d$
factor pairs in its window coincide projectively. Indeed, by unique
factorization each factor must match a proportional one in the
opposite window, and crossings force its position. Each window
omits one residue modulo $k$. Consequently $b\le k-2$ gives no
proportional column pair, $b=k-1$ gives exactly one, and $b=k$
gives all $k$. Every subset of repeated pairs occurs by choosing
squares distinct except at the specified pairs. The case $b\le k-2$
has at least $k+2$ directions and is settled by Theorem~\ref{thm:inverse}.

\begin{theorem}[The diagonal torus]\label{thm:diag}
For $a\in(\T)^k$ let $W_k(a)=\row[I_k\mid\diag(a_1,\ldots,a_k)]$.
This entire torus belongs to $Y$. An included diagonal value requires
$a_i=\pm1$ for all $i$. When $k$ is even all $2^k$ sign vectors work.
When $k$ is odd exactly the $2^{k-1}$ vectors with
$\prod_i a_i=(-1)^{\binom{k-1}{2}}$ work.
Their fibers have respectively one and two irreducible components
of dimension $k-1$. All these points belong to $\E$.
\end{theorem}

\begin{proof}
For $A_j\in\T$ let $w_j=j-k$ for $1\le j\le k$ and put
\[
 s_j=r^{w_j},\qquad s_{j+k}=A_j r^{w_j}.
\]
Every crossing compares distinct exponents. Hence the tuple is
admissible for sufficiently small nonzero $r$.
Column one misses residue $k$, column $j+1$ misses residue $j$
for $j<k$, and the second half has the same omissions.
In row $h$ the smallest order comes uniquely from choosing the
$h$ smallest available exponents for the $Z_0$ factors.
For a window missing $j$ this order is
\[
 L_h+|j-(h+1)|,\qquad
 L_h=-\sum_{i=1}^k w_i+2\sum_{i=1}^h w_i+w_{h+1}.
\]
Indeed the correction to the first two sums is $w_j$ for $j>h$,
and $2w_{h+1}-w_j$ otherwise. Thus after scaling by $r^{-L_h}$
only the two windows omitting $h+1$ survive. Their leading
coefficients are nonzero monomials.

Order the rows by $h=k-1,0,1,\ldots,k-2$ and divide by the surviving
left coefficients. These are one for column one and $\prod_{i<j} A_i$
for column $j+1$. The limit is $W_k(a)$ with
\begin{equation}\label{eq:aratios}
 a_1=\prod_{i<k}A_i,\qquad
 a_{j+1}=\frac{(-1)^{j-1}}{\prod_{1\le i\le k,\ i\ne j} A_i}
 \quad(1\le j<k).
\end{equation}
For the latter ratios the $j-1$ selected factors pass from $A_i r^{w_i}$
to $-r^{w_i}$, giving the wrap sign. Solve these equations by
\[
 A_k^{k-1}=\frac{(-1)^{\binom{k-1}{2}}}{a_1^{k-2}a_2\cdots a_k},
 \qquad A_j=(-1)^{j-1}a_1a_{j+1}A_k\quad(j<k).
\]
A root exists over $\C$, proving the inclusion.

For an actual lift the first and last coefficients of each product
column multiply to one, forcing the proportionality scalars to be
signs. The matching of factors above forces
$s_{i+k}=\eps_i s_i$ with $\eps_i=\pm1$. Conversely take arbitrary
$s_1,\ldots,s_k$ with $s_k=1$ and distinct nonzero squares. The sign
equations give an admissible tuple. Its column ratios are exactly
\eqref{eq:aratios} at $A_i=\eps_i$, since $v(\eps_i s_i)=\eps_i v(s_i)$.
Solving in signs gives one choice for even $k$ and two or none for
odd $k$ as stated. Each gives a disjoint relatively closed copy of
the open configuration space just described. Varying any one $a_i$
off its sign approaches the given value through omitted points.
\end{proof}

\begin{example}\label{ex:six}
For $k=3$ the two-parameter family $W_3(a,b,-1/(ab))$, $a,b\in\T$,
contains all four included diagonal values, at $a^2=b^2=1$.
Their full fibers are
\[
 (x,y,1,a\eta x,\eta y,b\eta),\qquad
 \eta=\pm1,\qquad x,y\in\T,\quad 1,x^2,y^2\text{ pairwise distinct}.
\]
For $k=4$ taking $A=(1+u,1,1,1)$ gives the explicit omitted family
\[
 W_4(1+u,1,-1/(1+u),1/(1+u))\longrightarrow W_4(1,1,-1,1).
\]
The endpoint has the lift $t=(-1,2,3,4,1,2,3,4)$ in original order.
\end{example}

\section{One proportional pair in balanced rank}\label{sec:one}
Rotate so $C_{k+1}=\delta C_1$ and normalize the first $k$ columns
to the identity. Exactly $k+1$ factor directions remain. In particular
$X=V_k$ and $Z=V_{2k}$ are independent. Write
\[
 V_j=A_j=x_jX+y_j Z,\qquad V_{j+k}=\eps_j A_j
 \quad(1\le j\le d).
\]
Here $\eps_j=\pm1$, the $x_j,y_j$ are nonzero, and
\[
 P_0=\prod_{j=1}^d A_j,\qquad
 \delta=\prod_{j=1}^d\eps_j,\qquad
 E_j=\prod_{i<j}\eps_i,\qquad G_j=(-1)^{j-1}\prod_{i>j}\eps_i .
\]
In product coordinates the columns at $1,j+1,k+j+1$ are
$P_0,E_j XP_0/A_j,G_j ZP_0/A_j$. The wrap sign is in $G_j$.

\begin{theorem}[The sign test]\label{thm:one}
On this stratum the remaining normalized columns and their readouts
have the form
\begin{equation}\label{eq:sign}
 C_{k+j+1}=u_j e_1+v_j e_{j+1},\qquad u_jv_j\ne0,\qquad
 B_j=(-1)^{j-1}\delta\frac{1+v_j^2-u_j^2}{v_j}.
\end{equation}
Call a list $\eps$ of signs \emph{compatible} if
$\prod_j\eps_j=\delta$ and $B_j=\beta\eps_j$ for one $\beta$ with
$\beta^2\ne4$. It is \emph{good} if the slopes
$(-1)^j\delta\eps_j v_j$ are pairwise distinct.

Each good compatible list contributes precisely two lifts and there
are no others. An included plane is interior exactly when every
compatible list is good. For $k=3$ every compatible list at an included
plane is good. For $k\ge4$, on included one-pair values,
\begin{equation}\label{eq:exceptional}
 y\in\E\quad\Longleftrightarrow\quad
 B_1=\cdots=B_d=0\quad\text{and}\quad
 v_i^2=v_j^2\text{ for some }i\ne j .
\end{equation}
\end{theorem}

\begin{proof}
\emph{Recovering the fiber.}
The relation $G_jZ=u_j A_j+v_jE_jX$ gives \eqref{eq:sign} and
\begin{equation}\label{eq:xy}
 (x_j,y_j)=(-E_jv_j,G_j)/u_j,\qquad
 x_j/y_j=(-1)^j\delta\eps_j v_j .
\end{equation}
The unit level is exactly $B_j=\beta\eps_j$. Conversely take
$\lambda+\lambda^{-1}=\beta$ and put
\[
 s_j=x_j+\lambda y_j,\quad s_k=1,\quad
 s_{j+k}=\eps_j s_j,\quad s_{2k}=\lambda.
\]
The levels supply the reciprocals. The slopes separate all required
directions and the product calculation recovers the plane. The two
roots give different $s_{2k}$. This exhausts the fiber.

\emph{A finite calculation in a neighborhood.}
The critical issue is to control nearby lifts even when the repeated
pairs separate. Keep the basis $X=V_k,Z=V_{2k}$, whose independence
is detected by $D_k,D_{2k}$. For general actual lifts write
$V_j=(x_j,y_j)$ and $V_{j+k}=(x'_j,y'_j)$ in this basis. Both
coordinates of each are nonzero by admissibility. Put
\begin{equation}\label{eq:localcross}
 r_j=x'_j/x_j,\qquad
 H_j=\frac{x'_j y_j}{x_j y'_j}
     =\frac{[L_j,j,k][L_j,j+k,2k]}{[L_j,j,2k][L_j,j+k,k]},
 \qquad L_j=[d]\setminus\{j\}.
\end{equation}
The equality follows by the Vandermonde calculation of
\eqref{eq:cross}. Both denominator determinants are nonzero
at the plane under consideration and $H_j=1$ there.
The rows $D_{2k},D_k$ respectively read the pure $X$ and $Z$
coefficients up to scalars. Set $P_i=D_{2k}C_i$ and $Q_i=D_k C_i$.
The following ratios use only nonzero entries at the center.
Dividing consecutive windows gives
\begin{align}
 x_1&=P_1/P_2,& y'_1&=Q_{k+1}/Q_{k+2},\nonumber\\
 x_{j+1}&=\frac{P_{j+1}}{P_{j+2}}\,r_jx_j,&
 y'_{j+1}&=-\frac{Q_{k+j+1}}{Q_{k+j+2}}\,
               \frac{H_j y'_j}{r_j}\quad(j<d),\label{eq:rec}\\
 \prod_j r_j&=P_{k+1}/P_1.&&\nonumber
\end{align}
In particular the minus sign comes from the incoming factor $-V_j$
in the second block.

Substitute $y_j=H_j y'_j/r_j$ into the two levels. Multiply the first
equation by $r_j^2$ and subtract $H_j$ times the second.
The mixed terms cancel and give
\begin{equation}\label{eq:square}
 r_j^2=\frac{H_j(1+(H_j-1)(y'_j)^2)}{1+(H_j-1)x_j^2},\qquad
 \beta r_j=\frac{1-r_j^2 x_j^2-(y'_j)^2}{x_j y'_j}.
\end{equation}
These are rational readouts independent of earlier root choices.
Indeed if $a=P_{j+1}/P_{j+2}$ and $b=-Q_{k+j+1}/Q_{k+j+2}$,
the triple $(A,B,C)=(x_j^2,(y'_j)^2,x_j y'_j)$ updates to
\[
 (a^2 r_j^2 A,\ b^2 H_j^2 B/r_j^2,\ ab H_j C).
\]
At the center all the $H_j$ equal one, so each recovered square
equals one. Thus $r_j^2,\beta r_j$ and
$\beta^2=(\beta r_1)^2/r_1^2$ are regular on a neighborhood.

Shrink so that all needed denominators and squares $r_j^2$ stay
nonzero and $\beta^2\ne4$. Adjoin roots $r_j,\beta$ of the recovered
squares. Require the prescribed values of $\beta r_j$ and
$\prod r_j$, both levels, and the identities on the reconstructed
products
\begin{equation}\label{eq:closed}
 T_i=\sum_{a=1}^k C_{ai}T_a \quad(1\le i\le n)
\end{equation}
in the normalized chart. These are closed conditions over a finite
root space. They retain meaning even if the first products become
dependent.

At the central value $r_j=\eps_j$ and all candidates have
$\beta\eps_j=B_j$, as can be read using any one actual lift.
For every choice the recursion gives \eqref{eq:xy}. In detail,
$x_1=-v_1/u_1$, $y'_1=\delta/u_1$, and the successive ratios
$x_{j+1}/x'_j$ and $y'_{j+1}/y_j$ are
$u_jv_{j+1}/(v_j u_{j+1})$ and $-u_j/u_{j+1}$ by \eqref{eq:xy}.
These ratios are independent of the signs. Since the signs have
product $\delta$, the recursion returns \eqref{eq:xy} for every
compatible list, not only for that of the chosen lift. If every compatible
choice is good, all candidates separate the required directions.
This is open on the finite space. Full rank then follows from
Proposition~\ref{prop:product} and the identities \eqref{eq:closed}
give the required plane. Lemma~\ref{lem:finite} proves interior in $Y$.

\emph{Forcing a bad choice.}
For $\beta\ne0$ any compatible choices differ at most by simultaneous
reversal, which preserves distinctness. A bad compatible list at an
included value therefore requires $\beta=0$. Fix that list, keep $v_j$
fixed, and use the branches through $u_j$ of
\begin{equation}\label{eq:bad}
 u_j(z)^2=1+v_j^2-(-1)^{j-1}\delta\eps_j v_j z .
\end{equation}
For each small $z$, perturbing the $v_j$ independently in this equation
makes all slopes distinct and gives actual lifts. Hence the unperturbed
planes lie in $Y$. At $z\ne0$ their readouts force the bad choice
up to reversal. Its equal slopes persist, so these planes have no lift.
They approach the given plane through omitted values.

For $d=2$ the prescribed product allows only simultaneous reversal.
For $d\ge3$ at $\beta=0$ we can force equal slopes inside any repeated
block of squares and adjust the product with a third sign. Without such
a block every choice is good. This proves \eqref{eq:exceptional}
and completes Theorem~\ref{thm:balanced}.
\end{proof}

\subsection{Fiber sizes and the first two ranks with a finite obstruction}
If $\beta\ne0$ an included one-pair value has two lifts for odd $d$
and four for even $d$. If $\beta=0$ group the $v_j$ by their squares.
No block of size at least three is possible at an included point.
In each pair $\{i,j\}$ the two slopes must be negatives, requiring
\[
 \eps_i\eps_j=(-1)^{i+j+1}v_i/v_j .
\]
For $r$ pairs and $s=d-2r$ singletons there are $2^{d-r-1}$ good
lists if $s>0$. If $s=0$ the product of these right sides must equal
$\delta$, giving $2^r$ good lists when compatible. Multiply each
count by two. In particular for $k=3$ all nondiagonal fibers have
four points and the four diagonal exceptions have dimension two.
Thus positive fiber dimension detects precisely $\E$ for $(3,6)$.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Included one-pair data & $k=4$ & $k=5$\\
\midrule
$\beta\ne0$ & 2, interior & 4, interior\\
$\beta=0$, all squares distinct & 8, interior & 16, interior\\
$\beta=0$, one pair & 4, outside the interior & 8, outside the interior\\
$\beta=0$, two pairs & impossible & 8, outside the interior\\
\bottomrule
\end{tabular}
\caption{Numbers of gauge-fixed lifts. The last entry requires the
product of the two pair signs to equal $\delta$.}
\label{tab:counts}
\end{table}

\begin{example}[One pair in rank four]\label{ex:rankfour}
Take $U=\sqrt{2+z}$ and $W=\sqrt{5+2z}$, with roots positive at zero.
Consider
\[
 \begin{pmatrix}
 1&0&0&0&1&U&-U&W\\
 0&1&0&0&0&-1&0&0\\
 0&0&1&0&0&0&1&0\\
 0&0&0&1&0&0&0&-2
 \end{pmatrix}.
\]
Here $\delta=1$, $v=(-1,1,-2)$ and all $B_j=z$.
For $z\ne0$ the signs are forced positive by the product, giving
equal first two slopes. Formula~\eqref{eq:bad} places these omitted
values in $Y$. At zero the good signs are $(h,-h,-1)$ for $h=\pm1$.
For $\lambda=\pm\ii$ the full shifted fiber is
\[
 (a,b,c,1,ha,-hb,-c,\lambda),\qquad
 (a,b,c)=\left(\frac{1+h\lambda}{\sqrt2},
 \frac{h-\lambda}{\sqrt2},\frac{-2+\lambda}{\sqrt5}\right).
\]
\end{example}

\begin{example}[The product constraint in rank five]\label{ex:rankfive}
Take $v=(1,1,2,2)$, $u=(\sqrt2,\sqrt2,\sqrt5,\sqrt5)$.
At $\delta=1$ one needs $\eps_1=\eps_2$ and $\eps_3=\eps_4$.
Four lists work and four fail, giving eight lifts and a failure
of interior. Changing just $\delta$ to $-1$ removes every lift.
For comparison, $v=(1,2,3,4)$, $u_j=\sqrt{1+v_j^2}$ and $\delta=1$
give sixteen lifts and an interior point.
\end{example}

\begin{corollary}\label{cor:96}
In $\Gr(4,8)$ the exceptional locus $\E$ has $96$ surface components
with four lifts apiece and sixteen isolated diagonal points with
three-dimensional fibers.
\end{corollary}
\begin{proof}
There are four choices of the proportional pair. In its chart
$u_j^2-v_j^2=1$, $u_jv_j\ne0$, with exactly one repeated pair of
squares $v_i^2=v_j^2$. Choose $\delta$, the pair of indices, and
the signs of $v_j/v_i$ and $u_j/u_i$ independently. These are
$4\cdot 2\cdot 3\cdot 2^2=96$ distinct pieces, each open in a product
of two irreducible conics. They are closed in $I$. Indeed the
proportional pair persists, and a diagonal limit in $I$ would have
$u_j=0$, $v_j^2=1$, contrary to the level relation.
Otherwise all coordinates in \eqref{eq:sign} stay nonzero by the
one-pair description, and a triple equality is impossible.
The signs are closed conditions. The remaining points follow from
Theorem~\ref{thm:diag}.
\end{proof}

\section{Seven labels and a missing normalization branch}\label{sec:seven}
Here $k=3$, $n=7$. Equal directions are allowed only at cyclic
distance three. These edges form a seven-cycle. Equalities must
form a matching, since the two neighbors of any vertex on this
cycle are at cyclic distance one in the original order. Every
matching occurs by choosing distinct squares for distinct blocks.
There are $1,7,14,7$ matchings of sizes $0,1,2,3$ respectively.
With at most two pairs Theorem~\ref{thm:inverse} gives interior
and two lifts. With three pairs rotate the unused position to $3$.
Deleting it leaves a path with a unique perfect matching
$(1,5),(2,6),(4,7)$. This is where the seven-label hypothesis enters.

\subsection{All lifts for the maximal matching}
Use $X=V_1$, $Z=V_3$ and write
\begin{equation}\label{eq:sevenlist}
 (X,B,Z,W,\alpha X,\gamma B,\eta W),\quad
 B=mX+\nu Z,\quad W=pX+qZ,\qquad \alpha,\gamma,\eta=\pm1 .
\end{equation}
The four directions are distinct. Write $d_0=mq-\nu p$.
The determinant of $XB,BZ,ZW$ in the monomial basis is $m d_0$.
Normalize them to $e_1,e_2,e_3$. Using
$BW=pXB+qBZ=mXW+\nu ZW$ gives
\begin{equation}\label{eq:seven}
 C_4=\frac{\alpha}{m}(p,q,-\nu)\tr,\quad C_5=\alpha\gamma e_1,\quad
 C_6=\gamma\eta(p,q,0)\tr,\quad C_7=-\frac{\eta}{\alpha} C_4.
\end{equation}
By \eqref{eq:dual} every lift has the same matching.
The columns recover $\alpha\gamma$ and $\eta/\alpha$, hence
$\gamma\eta$, then $p,q,\nu,m/\alpha$. Thus
$\beta=(1-p^2-q^2)/(pq)$ is fixed. Test each of the two signs of
$m$ for $\level(m,\nu)=1$ and $d_0\ne0$. Each passing sign gives
exactly two lifts, from the two roots of $\lambda+\lambda^{-1}=\beta$.
Both signs solve the level equation exactly when $\beta=0$, since
$m\nu\ne0$. In that case one loses the pivot precisely for $m^2=p^2$.
The good presentations when this happens are
\begin{equation}\label{eq:112}
 p^2+q^2=1,\quad pq\ne0,\qquad
 (m,\nu)=(-\tau p,\tau q),\qquad
 \tau,\alpha,\gamma,\eta\in\{\pm1\}.
\end{equation}
The other root still has to be tested in a neighborhood of $Y$.
Merely solving the level of $B$ does not show that a branch exists.

\subsection{An explicit endpoint}\label{sec:arc}
Fix $q=4/5$ and put
\begin{equation}\label{eq:N}
 D=(1,q/p,-q/p)\tr,\qquad
 N(p)=[I_3\mid D,\ e_1,\ (p,q,0)\tr,\ -D].
\end{equation}
At $p=3/5$ the good presentation has $\tau=1$ and
$\alpha=\gamma=\eta=-1$. The two actual shifted lifts are
\[
 (\lambda,y,1,w,-\lambda,-y,-w),\qquad
 y=q-p\lambda,\quad w=q+p\lambda,\quad \lambda=\pm\ii.
\]
For nearby $p$ the all-positive signs would force $B=W$. With
the negative signs $\level(-p,q)-1=2(p^2+q^2-1)$ must vanish.
To obtain the limiting planes in $Y$, use $W=(p,q)$,
$\beta=(1-p^2-q^2)/(pq)$ and replace $B$ by
$(p+z,q)/\sqrt{\level(p+z,q)}$ with the square root near one.
The positive signs give actual lifts for small nonzero $z$.
Normalize by the first three columns and let $z\to0$ in
\eqref{eq:seven}. Thus
\[
 \row N(p)\in Y\setminus I\ \longrightarrow\ \row N(3/5)\in I
 \qquad(p\to3/5,\quad p\ne3/5).
\]
In fact the minors span $\{1,p,p^{-1}\}$ by direct expansion, so the
projective closure is a conic in $Y$, with first pivot zero at both
added ends. At finite nonzero $p$ the pairs $C_1\parallel C_5$ and
$C_4\parallel C_7$ force the displayed matching by unique factorization.
The reversed matches would identify positions $1,6$ or $5,7$,
both forbidden. The sign test therefore gives exactly $p=\pm3/5$
on this conic.

\subsection{Keeping the equations at a singular pivot}\label{sec:finite7}
To vary the plane freely near a maximal matching, normalize the
first three columns and write
\[
 C_i=(a_i,b_i,c_i)\tr\quad(4\le i\le6),\qquad -C_7=(g,h,j)\tr .
\]
Keep $X,B,Z,W$ for the first four factors without requiring repetitions.
For any actual lift
$W(V_5-c_4 Z)=B(a_4 X+b_4 Z)$.
Since $W$ and $B$ cannot be proportional, $a_4X+b_4 Z=\kappa W$
and $V_5=\kappa B+c_4 Z$. Also $XV_7=gXB+hBZ+jZW$, so
$h\nu+jq=0$. For $V_6=xX+yZ$, comparing $X^2$ coefficients in
columns five and six gives $a_5=\kappa x$ and $a_6=g x$.

Define on the ambient open set
\begin{equation}\label{eq:coords7}
 \begin{aligned}
 x&=a_6/g,& \kappa&=a_5/x,& (p,q)&=(a_4,b_4)/\kappa,\\
 H&=h/q,&\nu&=-j/H,&R&=g-pH,\\
 T&=c_4+\kappa\nu,&\ell&=c_5/c_4,&z&=x-p\ell .
 \end{aligned}
\end{equation}
All denominators are nonzero at the maximal matching.
The ambient chart has coordinates
\[
 (p,q,\nu,T,\ell,R,\kappa,x,H,b_5,b_6,c_6).
\]
Recover $g=R+pH$, $h=qH$, $j=-\nu H$, $c_4=T-\kappa\nu$ and
the remaining entries by reversing the operations.

Set $\beta=(1-p^2-q^2)/(pq)$ and adjoin a root $m$ of
\begin{equation}\label{eq:root7}
 m^2+\beta\nu m+\nu^2-1=0,\qquad d_0=mq-\nu p .
\end{equation}
Require unit levels for
\begin{equation}\label{eq:more7}
 V_5=(\kappa m,T),\qquad V_6=(x,q\ell+\nu z/m),\qquad
 V_7=R B+H m W .
\end{equation}
Impose also
\begin{equation}\label{eq:out7}
 b_5=\kappa q\ell+\frac{Tz}{m},\qquad
 b_6=gq\ell+\left(h+\frac{\nu R}{m}\right)z,\qquad
 c_6=H d_0\ell .
\end{equation}
First impose the $V_5$ level, so
$m\kappa(\kappa m+\beta T)=1-T^2$. Near $T=0$ this makes $m$
invertible on the closed space, even if $\nu^2=1$. Thus the
construction is finite.

To verify the formulas, for $d_0\ne0$ use
$d_0 XZ=qBZ-\nu ZW$ and $d_0 Z^2=mZW-pBZ$.
Expanding $V_5V_6$ gives $c_5=c_4(my-\nu x)/d_0$.
Thus $my-\nu x=d_0\ell$, giving the formula for $V_6$.
Expanding $V_6V_7$ with $V_7=gB+H d_0Z$ gives the remaining
entries. Conversely the identities on products after multiplication
by the first block hold identically, even at $d_0=0$, by substitution.
All actual lifts therefore occur in this finite space, and each
candidate satisfying the crossing inequalities and $\beta^2\ne4$
gives actual lifts.

At a maximal matching $T=R=\ell=0$. Every candidate has
$\kappa m=\pm1$. Hence it must be one of the signs tested in
\eqref{eq:seven}, before testing $d_0$. The other possible crossing
failures there reduce to the same determinant, since the four
initial directions avoid both axes except at their designated
positions. Outside \eqref{eq:112} every candidate at an included
maximal matching works, and Lemma~\ref{lem:finite} gives interior.
For example, at $p=q=\nu=1/3$, $m=-8/3$ the second root of
\eqref{eq:root7} is $1/3$ and has zero pivot. But it gives
$\level(V_5)=1/64$ and supplies no branch.

\subsection{The two images and the normalization}\label{sec:branches}
\begin{theorem}\label{thm:branches}
At any point $y$ of \eqref{eq:112}, the reduced complex analytic germ
has local ring
\begin{equation}\label{eq:ring}
 \mathcal O^{\rm an}_{Y,y}\simeq
 \C\{a,t,u_1,\ldots,u_4,v_1,\ldots,v_4\}/(u_i v_j:1\le i,j\le4).
\end{equation}
On its two smooth branches $G=\{v=0\}$ and $B'=\{u=0\}$ the image
and its exceptional subset have germs
\[
 I=G\cup(B'\cap\{t\ne0\}),\qquad
 \E=\{u=v=0,\ t=0\}.
\]
Each of the two actual lifts maps a neighborhood biholomorphically
onto a neighborhood in $G$. The punctured arc of \eqref{eq:N} lies
on $B'$.
\end{theorem}

\begin{proof}
Use $P'=(p,q,\nu,T,\ell,R)$ as six base coordinates.
At the center the roots $m_g=-\tau p$, $m_b=\tau p$ give the same
$\kappa=\alpha/m_g$, $x=\gamma m_g$, $H=\eta/m_g$. Each satisfies
every equation \eqref{eq:root7}--\eqref{eq:out7}.
At the specified endpoint these data are
\[
 (\kappa,x,H)=(5/3,3/5,5/3),\quad
 (m_g,m_b)=(-3/5,3/5),\quad(d_g,d_b)=(-24/25,0).
\]
Both roots are simple. On either analytic choice solve the three
levels for $\kappa,x,H$. Their Jacobian is diagonal at the center
with entries $2\kappa m^2,2x/m^2,2H m^2$, all nonzero. The other
three outputs $b_5,b_6,c_6$ are explicit. Thus the finite calculation
has two smooth graphs over $P'$ near the fiber. Finiteness excludes
additional local sheets.

On the good graph all required determinants are units. On the
other graph only the pairs $(2,4),(2,7),(4,6),(6,7)$ can coincide.
Their determinants in that order are
\[
 d_0,\qquad Hm d_0,\qquad -z d_0/m,\qquad (xH-g\ell)d_0 .
\]
All multipliers are units at the center. Use $t=q m_b(P')-\nu p$
on \emph{both} bases and let $a=q-q_0$ with $q_0$ the central value.
Together with $(\beta,T,\ell,R)$ these are coordinates since
$\partial_p\beta=-2/q$ and $\partial_\nu t=-1/p$ at the center.
Thus the second graph has an admissible dense open part $t\ne0$.
Both graphs lie in $Y$, and their union exhausts its germ by density
and closedness of the finite image. On $Tz\ne0$ the inverse is
$m=Tz/(b_5-\kappa q\ell)$. The disjoint graphs are therefore finite
and generically one-to-one over the reduced germ and are smooth,
giving its normalization.

To identify the intersection ideal, equate the six graph outputs.
Modulo equality of $\kappa,x,H$, subtract the two $V_5$ levels.
Using $m_g+m_b=-\beta\nu$ yields
\[
 (m_g-m_b)\kappa\beta(T-\kappa\nu).
\]
Every factor other than $\beta$ is a unit. The three differences in
\eqref{eq:out7} are $T,R,\ell$ times the respective units
\[
 z(1/m_g-1/m_b),\qquad \nu z(1/m_g-1/m_b),\qquad Hq(m_g-m_b).
\]
Conversely on $\beta=T=\ell=R=0$ the roots have the same square.
The equations become $\kappa^2 m^2=1$, $x^2=m^2$, $H^2m^2=1$,
so the chosen local solutions and all remaining entries coincide.
The four parameters cut out a smooth reduced surface. Thus they
generate the full difference ideal.

The ring of the union is the fiber product of the two graph rings
over this common quotient, by the exact sequence for the intersection
of two ideals. Calling the two copies of $(\beta,T,\ell,R)$ respectively
$u,v$ gives \eqref{eq:ring}. At the good root choose either local
solution of $\lambda+\lambda^{-1}=\beta$. The level formulas recover
$s_i=\lambda x_i+y_i$ analytically. Conversely the coordinates of
the factors in the basis $v(s_1),v(1)$ are analytic at both lifts.
This proves the assertion about their images.

The second root works exactly at $t\ne0$, so the omitted germ is
$\{u=0,t=0,v\ne0\}$. In \eqref{eq:N} the coordinates
$a,t,T,\ell,R$ vanish, $m_b=p$, and
$\beta=(1-p^2-q^2)/(pq)$ varies. This is the punctured $v_1$-axis.
At every point of $u=v=0,t=0$ the same local variation on the
second graph gives omitted values in its neighborhood. Elsewhere
on the included germ all candidates lift, so the finite-map test
gives Zariski interior there. This establishes the assertion for $\E$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth]
\foreach \dx/\lab/\ax in {0/First branch/$u_1$,7.5/Second branch/$v_1$}{
\begin{scope}[xshift=\dx cm]
\fill[soft] (-2.42,-1.28) rectangle (2.42,1.28);
\draw[axis,->] (-2.68,0)--(2.74,0) node[below] {\ax};
\draw[sea,very thick,->] (0,-1.42)--(0,1.55) node[above] {$t$};
\ifdim\dx pt>0pt
\draw[hot,very thick] (-2.42,0)--(-.08,0) (.08,0)--(2.42,0);
\node[hot,font=\small,anchor=north] at (1.3,-.13) {omitted};
\else
\node[ink,font=\small] at (1.2,.56) {both lifts};
\fi
\fill[ink] (0,0) circle (2.9pt);
\node[font=\small\bfseries,ink] at (0,-1.83) {\lab};
\end{scope}}
\end{tikzpicture}
\caption{Real slices with $a=0$ and the other normal coordinates zero.
The vertical axes are identified. The point at the origin of the
right slice is supplied by the first branch. Its punctured horizontal
line is omitted.}
\label{fig:branches}
\end{figure}

There are $7\cdot 2^4=112$ curves in \eqref{eq:112}. The columns
recover $\tau=\nu/q$, then $m$ and the three other signs, so each
choice is a separate copy of the indicated open conic. They are
closed in $I$. In a limit that still lifts the matching persists
by \eqref{eq:dual}, cannot enlarge, and its nonzero coordinates
and fixed signs are recovered in the same chart. This completes the
seven-label assertion of Theorem~\ref{thm:unbalanced}. The two
analytic branches are consistent with the irreducibility of $Y$.
A Zariski neighborhood of either lift has dense image but its
image contains no Zariski neighborhood of the endpoint.

\section{Eight labels and the two repetition signs}\label{sec:eight}
At $(3,8)$ equalities can occur only at distance three or four.
No direction occurs three times, since the three cyclic gaps would
sum to at least nine. The graph of allowed equalities is an octagon
in step-three order with all four diameters. The generating polynomial
of matchings by size is
\[
 1+12z+42z^2+44z^3+7z^4.
\]
For instance these coefficients follow by deleting a vertex $v$ or
matching it with each neighbor, using
$F(G)=F(G-v)+z\sum_{w\sim v}F(G-\{v,w\})$, $F(\varnothing)=1$.
Every matching occurs. The $99$ patterns with at least five directions
are interior with four lifts by Theorem~\ref{thm:inverse}.
The other seven patterns are the perfect matchings.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.92]
\foreach \f/\word in {0/ABCDBADC,1/ABCDABDC,2/ABCDABCD}{
\begin{scope}[shift={({5.36*\f},0)}]
\foreach \i/\j in {0/1,1/4,2/7,3/2,4/5,5/8,6/3,7/6}{
  \coordinate (p\j) at ({112.5-45*\i}:1.46);
  \node[font=\small] at ({112.5-45*\i}:1.81){$\j$};}
\draw[axis] (p1)--(p4)--(p7)--(p2)--(p5)--(p8)--(p3)--(p6)--cycle;
\foreach \i/\j in {1/5,2/6,3/7,4/8}{\draw[axis,densely dotted] (p\i)--(p\j);}
\ifnum\f=0 \draw[sea,very thick] (p1)--(p6) (p2)--(p5) (p3)--(p8) (p4)--(p7);\fi
\ifnum\f=1 \draw[sea,very thick] (p3)--(p8) (p4)--(p7);
\draw[hot,thick] (p1)--(p5) (p2)--(p6);\fi
\ifnum\f=2 \foreach \i/\j in {1/5,2/6,3/7,4/8}{\draw[hot,thick] (p\i)--(p\j);}\fi
\foreach \j in {1,...,8}{\fill[ink] (p\j) circle (2pt);}
\node[font=\small,ink] at (0,-2.23) {$\word$};
\end{scope}}
\end{tikzpicture}
\caption{Perfect matchings in step-three order. Each word below a
diagram is in ordinary label order. From left to right the rotational
orbits have two, four and one labeled patterns.}
\label{fig:eight}
\end{figure}

Without a diameter there are the two perfect matchings of the cycle.
With two diameters the two remaining opposite vertex pairs must be
adjacent as pairs, giving four choices. One diameter leaves two odd
paths, and three force the fourth. This gives Figure~\ref{fig:eight}.
Rotate and change signs so a chosen lift has identical forms at the
two occurrences of each letter. This is an invertible change of
the measurement problem. Use the first four factors $X,B,Z,W$
and the coordinates $B=mX+\nu Z$, $W=pX+qZ$ as at seven labels.

\subsection{A finite quadratic for nearby planes}\label{sec:quad8}
In the normalized chart write $C_i=(a_i,b_i,c_i)\tr$,
$C_4=(a,b,c)\tr$ and $-C_8=(g,h,j)\tr$. At the three patterns
$a,b,h,a_5$ are nonzero. For an actual lift near the data, column four
gives $\kappa W=(a,b)$ and $V_5=\kappa B+cZ$ as in
Section~\ref{sec:finite7}. Since $XV_8=gXB+hBZ+jZW$, one has
$h\nu+jq=0$. Scale every even form by $\kappa$ and write the list as
\begin{equation}\label{eq:list8}
 X,\ (\xi,w),\ Z,\ (a,b),\ (\xi,w+c),\
 (a_5,Y_0),\ (u,v),\ (g\xi,S).
\end{equation}
Each consecutive product has acquired the same factor $\kappa$.
The $X^2,XZ$ coefficients of columns five and six and the last column
give
\begin{align}
 w&=-jb/h,& \xi Y_0&=b_5\xi+c_5a-ca_5,& S&=h\xi+ja+gw,\nonumber\\
 u&=a_6\xi/a_5,&
 v&=(a_6w+b_6\xi+c_6a-uY_0)/a_5 .&&\label{eq:read8}
\end{align}
In particular $u,v,S$ are affine in $\xi$ since $u$ is a multiple of
$\xi$. Column seven's mixed coefficient gives the quadratic
\begin{equation}\label{eq:quadratic}
 u S+v g\xi=a_7w+b_7\xi+c_7a .
\end{equation}
Its leading and constant coefficients are nonzero at all three patterns,
as computed below. Shrink to keep both nonzero, divide by the leading
coefficient and adjoin $\xi$. Its reciprocal is regular as well.
Require \eqref{eq:closed} for the scaled products, with the wrap sign.
The odd levels must be one and the scaled even levels must agree.
After recovering $\beta$ and the common even level as below, these are
closed identities. A candidate with nonzero common even level,
$\beta^2\ne4$ and distinct directions at crossing distances gives
four lifts by choosing the two roots of the common level to undo
the scaling, and the two solutions for $\lambda$.

\begin{proposition}\label{prop:reverse}
The six perfect matchings with a reversal give only interior
values, with four lifts each.
\end{proposition}
\begin{proof}
In both words $ABCDABDC,ABCDBADC$ one has
$C_5=e_1,C_7=e_3,V_8=Z$, and $g=0$, $h=q/d_0$, $j=-\nu/d_0$
with $d_0=mq-\nu p\ne0$. Set
$D=(p,q,0)\tr$, $F=(p,q,-\nu)\tr/m$. Direct multiplication gives
\[
\begin{array}{c|cccc}
 & C_4 & C_6 & w & a_6\\ \hline
 ABCDABDC & F & D & \nu/m & p\\
 ABCDBADC & D & F & \nu & p/m .
\end{array}
\]
Equation~\eqref{eq:quadratic} becomes $a_6\xi(h\xi+ja)=a$,
with both extreme coefficients nonzero. The $Z^2$ coefficient of
column seven gives $vS=b$. Thus $u,v,S$ are nonzero on every
remaining root. Recover $\beta=(1-u^2-v^2)/(uv)$ and the common
even level $\level(g\xi,S)$ on a neighborhood by
Lemma~\ref{lem:finite}.

In the first word $w+c=0$, so $\xi^2=1$ by the level of the fifth
form. In the second $c=0$ gives $Y_0=0$, hence the scaled sixth
form is $(1,0)$ and $S^2=1$. Either way a different root would have
to negate both $\xi$ and $S$ since $\xi S$ is fixed. This contradicts
$S=h\xi+ja$ with $ja\ne0$. The only remaining candidate is the
actual one up to the two independent choices already described.
All tests hold on it, giving the claim by Lemma~\ref{lem:finite}.
\end{proof}

\subsection{The repeated word}
For $ABCDABCD$ normalize the signs of the last four factors to obtain
\begin{equation}\label{eq:repeated}
 [I_3\mid F,e_1,e_2,e_3,-F],\qquad
 F=(P,Q,-N)\tr,\quad PQN\ne0 .
\end{equation}
Every lift has these four repeated directions by \eqref{eq:dual}.
If $V_{j+4}=\eps_jV_j$, the middle three column equalities require
$\eps_j\eps_{j+1}=1$ for $1\le j\le3$. Thus all signs are a single
$r=\pm1$. For this test write
\[
 (a,b,c)=r(P,Q,N),\qquad
 \Delta=b-ac,\quad L=c-ab,\quad R=a-bc,\quad A=a^2+b^2-1-c^2 .
\]
Here $c$ refers to the signed $N$, independently of the coordinates
in \eqref{eq:read8}.

\begin{theorem}[Repetition signs]\label{thm:repeated}
A sign is called regular when
$\Delta LR\ne0$ and $A^2\ne4L^2$. Each regular sign gives four lifts.
A sign with $\Delta\ne0$ and $L=A=0$ gives a one-dimensional family
of lifts. All other signs give none. An included plane on the repeated
word is interior precisely when both signs are regular, in which case
it has eight lifts.
\end{theorem}

\begin{proof}
\emph{Testing a sign.}
The fourth column forces
$B=m(X+cZ)$ and $W=m(aX+bZ)$. Distinctness requires $\Delta\ne0$,
and the levels are exactly
\[
 \beta L=A,\qquad K=1+c^2+\beta c=m^{-2},\qquad LK=-\Delta R .
\]
The last identity follows by substitution. When $L\ne0$ the unique
$\beta$ must have $\beta^2\ne4$ and $K\ne0$. These are exactly the
regular cases after imposing distinctness. There are two choices
each for $m$ and $\lambda$. When $L=A=0$ and $\Delta\ne0$ one may
choose any $\beta$ avoiding the finite exceptional set
$\beta=\pm2$ or $K=0$, then choose $m,\lambda$ as above.
This proves the fiber assertion.

\emph{Sufficiency for interior.}
In the notation of \eqref{eq:list8} the data \eqref{eq:repeated}
give $w=N$, $u=0$, $v=\xi$, $S=Q\xi$ and $g=P$.
Equation~\eqref{eq:quadratic} is $P(\xi^2-1)=0$.
Equality of levels of the second and fourth scaled forms near this
point gives
\[
 \beta(\xi w-a_4 b_4)=a_4^2+b_4^2-\xi^2-w^2 .
\]
At the two central roots the respective denominators are exactly
$L$ for $r=\xi$. If both signs are regular, recover $\beta$ and
the common level $\level(a_4,b_4)$ on a neighborhood. At the center
the even scaled forms are
$(r,N),(P,Q),(1,rN),(rP,rQ)$ and the odd forms are $X,Z,rX,rZ$.
All roots satisfy the admissibility tests, so
Lemma~\ref{lem:finite} gives interior in $Y$.

\emph{Forcing a sign.}
First fix $r$ giving no lift and consider
\begin{equation}\label{eq:force8}
 [I_3\mid F,e_1,e_2,z e_2+w e_3,-r z e_1-w F].
\end{equation}
For $z\ne0$ the argument of Theorem~\ref{thm:line} forces
$V_5=rX$, $V_6=rB$, $V_7=rZ$ and $V_8=r(zB+wW)$, since
the other sign would change the $e_1$ coefficient in the last
column. In particular the same $B,W$ levels and distinctness are
necessary, excluding every lift.

For regular triples with this sign, the last level reads
\[
 z^2+w^2+\Gamma zw=1,\qquad
 \Gamma=\frac{2(a+bc)+\beta(b+ac)}{K}
        =\frac{1+a^2-b^2-c^2}{R}.
\]
This follows by expanding $\level(zB+wW)$ and using the level
identities. At $z=0,w=1$ the crossing brackets are nonzero.
The last expression extends $\Gamma$ analytically to every triple with
$R\ne0$. If $R\ne0$ at the failed triple, solve for $w$ near one analytically
in $z$ and in nearby triples. Regular triples are dense. For each
of them \eqref{eq:force8} gives actual measurements for sufficiently
small $z$, so equations of $Y$ vanish throughout the common analytic
disk by continuation in $z$. Taking the limit of triples places the
punctured arc at the failed triple in $Y\setminus I$. This requires
no uniform radius of admissibility.

If $R=0$ and $L\ne0$, rotate once, moving the signed first factor to
the end and reversing its sign again. In factors this sends
$(X,B,Z,W,rX,rB,rZ,rW)$ to $(B,Z,W,rX,rB,rZ,rW,X)$.
Renormalizing the first three columns gives
\[
 (P',Q',N')=(-Q/P,N/P,-1/P),\qquad R'=rL/a^2.
\]
The repetition sign is unchanged. The preceding argument now applies.

Finally, if $R=L=0$ then $c=ab$ and $b^2=1$, a case including
the free families. Vary $a,b$ slightly with $c=ab$ and $a^2,b^2\ne1$.
Then $L=0$, $A=-(a^2-1)(b^2-1)\ne0$ and $R\ne0$. The failed triples
lie in $\overline{Y\setminus I}^{\,Y}$ by the previous construction,
and so does their limit. This also excludes interior whenever a sign
has a free family. Together with Proposition~\ref{prop:reverse} this
proves Theorem~\ref{thm:unbalanced}.
\end{proof}

\begin{table}[htbp]
\centering
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
$(P,Q,N)$ & $r=-1$ & $(P,Q,N)$ & $r=-1$\\ \midrule
$(-1,1,1)$ & $\Delta=0$ & $(-1,2,1/2)$ & $K=0$\\
$(-1,-1,2)$ & regular & $(2,-1,2)$ & free $\beta$\\
$(-1,-1,3)$ & $\beta^2=4$ & $(2,1/2,-1)$ & $L=0,\ A\ne0$\\
\bottomrule
\end{tabular}
\caption{Examples on the repeated word. In all six examples the sign $r=1$ is regular. The first entry is the endpoint of Theorem~\ref{thm:line}.}
\label{tab:regimes}
\end{table}

\section{What the fiber detects}\label{sec:end}
In all the cases treated here every positive-dimensional fiber occurs
over a point of $\E$. At $(3,7)$ this says nothing, because every included
fiber there is finite. The converse holds at $(3,6)$ but fails for all
balanced ranks $k\ge4$ and at $(3,7)$ and $(3,8)$.
For arbitrary $k\ge4$ in \eqref{eq:sign}, take $\delta=1$,
$v_1=v_2=1$ and all remaining $v_j$ positive and pairwise distinct
with $v_j>1$. Put $u_j=\sqrt{1+v_j^2}$. There is a good choice with
$\eps_1=\eps_2$, and a bad one with the product corrected by a third
sign. This gives a finite fiber in $\E$ uniformly in rank.

The difference between six and seven labels already appears in
the simplest sign test. At six labels the two one-pair signs of
fixed product can only reverse together, preserving distinctness.
At seven labels a fourth direction remains even at a maximal matching.
Fixing $W$ fixes the conic, whereas changing just one coefficient
can send $B$ onto $W$. The branch calculation shows why counting
actual lifts overlooks the lost choice.

\subsection*{Scope of finite checks}
For Table~\ref{tab:counts} the discrete possibilities are partitions
of the $d$ indices by equal $v_j^2$, the signs of the $v_j$ relative
to representatives, the two products $\delta$, the zero vector or
a sign pattern for the $B_j$ of common nonzero square, and the trial
signs $\eps_j$. After clearing the $u_j$, the product identities use
integer representatives. The crossing and level tests depend only
on these choices once the nonzero conditions and $\beta^2\ne4$ hold.
Direct comparison of product determinants, levels and sign counts
gives $5{,}760$ trials in rank four and
$15\cdot16\cdot2\cdot17\cdot16=130{,}560$ in rank five.
A separate finite check groups direct signed products at unit phases
of the form $(x+\ii y)/25$ with $x,y$ integral and $x^2+y^2=625$.
The sampled sets give $2{,}560$ planes from $11{,}264$ rank-four tuples
and $10{,}240$ planes from $77{,}824$ rank-five tuples. These are
checks on chosen finite inputs. The uniform statements follow from
the reconstruction and degeneration arguments.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems.
The proofs, text, software and other artifacts of this program were primarily
generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code)
operating adversarially: results were reviewed in multi-model audits, each system
checking work produced by the other. The author designed and directed the research
program.

The accompanying programs test selected identities and finite examples. The
statements for all ranks and all complex parameters rely on the arguments in the
text and on the cited theorems.

The decision to circulate this paper, and the judgment that the process behind it
makes the results worth a referee's time, are the author's. The results are
offered as proof candidates pending external review.

\smallskip
\noindent{\footnotesize \copyright\ 2026 Adam Guetz.
Text and original figures licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Original software licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.}


\begin{thebibliography}{9}
\raggedright
\bibitem{Gal} P.~Galashin, \emph{Critical varieties in the Grassmannian},
Comm.\ Math.\ Phys.\ \textbf{401} (2023), 3277--3333.
All locators refer to \href{https://arxiv.org/pdf/2102.13339v2}{arXiv:2102.13339v2}.
\bibitem{allparts} A.~Guetz, \emph{The critical variety of a positroid cell:
irreducibility, equations, and an effective positive description}, preprint, 2026.
\href{https://doi.org/10.5281/zenodo.25587627}{doi:10.5281/zenodo.25587627}.
\bibitem{ranktwo} A.~Guetz, \emph{Openness and singularities of rank-two
critical varieties}, preprint, 2026.
\href{https://doi.org/10.5281/zenodo.25508516}{doi:10.5281/zenodo.25508516}.
\end{thebibliography}
\end{document}